\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Partition function zeros and the information in one equilibrium sample},pdfauthor={Yan Ru Pei},pdfkeywords={partition function zeros, Fisher zeros, thermodynamic length, mutual information, random-cluster model, Curie-Weiss model}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\calN}{\mathcal N}
\newcommand{\calC}{\mathcal C}
\newcommand{\dd}{\mathrm d}
\newcommand{\KL}{D}
\newcommand{\ind}{\mathbf 1}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Partition function zeros and the information\\in one equilibrium sample}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 2026\\[1pt]\small\href{https://doi.org/10.5281/zenodo.25672051}{https://doi.org/10.5281/zenodo.25672051}}
\begin{document}
\maketitle
\begin{abstract}
How many values of a field can one distinguish from a single equilibrium
configuration? For finite exponential families we compare this number,
at fixed maximal error below one half, with the square root of the number
of partition function zeros in the corresponding complex disk. We assume
subquadratic growth of the symmetrized log partition function across
scales and a lower bound on the variance throughout the real interval.
The capacity is half the logarithm of the zero count up to a bounded
error. We apply the comparison to the critical Curie--Weiss model and
to planar random-cluster squares with \(2<q\le4\).
For squares coupled through their perimeters, the zero count along
a common signed variation is comparable to the sum of the coordinate
counts in the stated windows. With separately adjustable fields,
the capacity is half the sum of their logarithms up to a bounded
error per square.
\end{abstract}

\section{A single observation}\label{sec:one}

Suppose an experimenter sets a field to one of several agreed values,
draws one equilibrium configuration and hides the setting. How large
can the list of values be if the observer must identify the setting
with small error, whichever value was chosen?
At criticality, a large susceptibility can make nearby fields easy to
distinguish. The answer for a whole interval depends on how that
susceptibility is distributed over the interval.

Let \(w\) be positive on a finite set \(\Omega\), and let
\(X\colon\Omega\to\R\). Write
\[
 Z(z)=\sum_{\omega\in\Omega}w(\omega)e^{zX(\omega)},\qquad
 P_t(\omega)=\frac{w(\omega)e^{tX(\omega)}}{Z(t)},\qquad F(t)=\log Z(t)
\]
for complex \(z\) and real \(t\). The observation is \(\omega\).
The conditional law given \(X\) is independent of \(t\), so observing
\(X\) suffices, allowing randomized decisions. All logarithms are natural.
Let \(\calN(R)\) count the zeros of \(Z\) in \(|z|\le R\), with multiplicity.
The real interval is \(I_R=[-R,R]\). Put
\[
 V(r)=F(r)+F(-r)-2F(0),\qquad
 \Lambda(R)=\int_{I_R}\sqrt{F''(t)}\,\dd t,\qquad
 S(R)=\sum_{\omega}\sup_{t\in I_R}P_t(\omega).
\]
Here \(F''(t)=\Var_t X\) is the Fisher information.
Thus \(\Lambda\) is thermodynamic length in the Fisher metric
\cite{Crooks}, also the Jeffreys integral. The quantity \(S\) is the
Shtarkov sum.

For \(0<\varepsilon<1/2\), let \(M_\varepsilon(R)\) be the maximum size
of a finite subset of \(I_R\) admitting a common decoder whose error
probability is at most \(\varepsilon\) at each member. Write
\(\calC(R)=\sup_\pi I_\pi(t;\omega)\), with the supremum over all
probability measures on \(I_R\). The family, including its support,
may change from one experiment to the next.

\begin{theorem}\label{th:scalar}
Suppose \(V>0\) on \([r_-,r_+]\), where \(0<r_-<r_+\), and for
fixed \(C_0\ge1\) and \(\eta<2\),
\begin{equation}\label{eq:growth}
 V(r)\le C_0(r/u)^\eta V(u)\qquad(r_-\le u\le r\le r_+).
\end{equation}
There is \(T\ge2\) depending only on \(C_0,\eta\) such that, for
\(Tr_-\le R\le r_+/2\) with \(V(R)\ge1\),
\(\calN(R)\asymp V(R)\). If also, for fixed \(c_0>0\),
\begin{equation}\label{eq:curvature}
 \Var_t X\ge c_0 V(R)/R^2 \qquad (t\in I_R),
\end{equation}
then
\begin{align}
 M_\varepsilon(R)&\asymp S(R)\asymp\Lambda(R)\asymp\sqrt{\calN(R)},
 \label{eq:common}\\
 \calC(R)&=\tfrac12\log\calN(R)+O(1).\label{eq:capacity}
\end{align}
For the uniform prior on \(m\ge2\) equally spaced points including
both endpoints, \(I_\pi(t;\omega)=\log\min\{m,\sqrt{\calN(R)}\}+O(1)\).
All constants are uniform given \(C_0,\eta,c_0\) and, for the decoding
bound, \(\varepsilon\).
\end{theorem}

A fair sign with values \(\pm a\) shows what can go wrong.
Its transform is \(\cosh(az)\). For \(ar\ge1\) we have \(V(r)\asymp ar\),
and the zeros at \(i\pi(k+1/2)/a\), \(k\in\mathbb Z\), give
\(\calN(R)\asymp aR\) as \(aR\to\infty\). There are only two possible
observations. Indeed, \(F''(R)=a^2/\cosh^2(aR)\) is too small for
\eqref{eq:curvature}. In the other direction, the sum of \(m\)
independent fair signs has transform \(\cosh(z)^m\).
On a fixed small interval \(F''\asymp m\), yet the disk of radius
less than \(\pi/2\) is zero-free. In this example \(V(r)\asymp mr^2\)
near zero, so a uniform exponent below two fails on long ranges of scales.

\paragraph{Relation to previous work.}
Gr\"unwald and Harremo\"es \cite[Theorem~9 and Section~III.C]{GH}
compare finiteness of the Jeffreys integral and the Shtarkov sum on
truncated exponential families. J{\o}rgensen et al.\ \cite[Section~II]{Jo}
use thermodynamic length to define a loss for Bayesian thermometry.
For arbitrary interval priors, G\'orecki et al.\
\cite[Theorem~1]{GLMM} give the upper bound
\(I_\pi\le\log(1+\Lambda/2)\).
We use their likelihood argument and the affinity bound of
Haussler and Opper \cite[Theorem~2]{HO}. The issue here is to match
the statistical bounds to each other and to a complex zero count
uniformly in the size of the system and the width of the interval.

The analytic step comes from the proof for random-cluster squares
in \cite[Section~4]{Square}. In that setting the disk count for
one square is already known. We prove a comparison with the number of
readable field values and allow several squares to interact. When the
fields vary together, even in opposite directions, the individual
zero counts add up to constant factors. When the fields can be
chosen separately, the corresponding numbers of readable values
multiply up to a factor exponential in the number of squares.
The distinction follows from a conditional variance estimate and
does not require independent configurations.

\section{Counting zeros and distinguishing parameters}\label{sec:proof}

\subsection{The analytic estimate}

Put \(G(z)=Z(z)e^{-zF'(0)}/Z(0)\) and \(K(t)=\log G(t)\) on the real
axis. Then \(K(0)=K'(0)=0\), \(K\) is convex and nonnegative, and
\(V(r)=K(r)+K(-r)\). Define
\[
 J(r)=\sum_{|z_j|\le r}\log\frac r{|z_j|},\qquad
 U(r)=\log\max_{|z|\le r}|G(z)|,
\]
where the \(z_j\) are the zeros, repeated with multiplicity.
Jensen's formula and \(|G(z)|\le G(\Re z)\) give
\(0\le J(r)\le U(r)\le V(r)\).

We recall the cancellation from \cite[Lemma~4.1]{Square}.
For \(0<u\le R/2\),
\begin{equation}\label{eq:poisson}
 \tfrac12 V(u)\le J(R)+C(u/R)^2 U(R).
\end{equation}
Indeed, majorize \(\log|G|\) by the Poisson integral of its boundary
values and average at \(u\) and \(-u\). The two kernels have opposite
linear terms, so their average differs from \(1\) by at most
\(C(u/R)^2\), uniformly in the angle. The boundary mean of
\(\log|G|\) is \(J(R)\ge0\), and its positive part is bounded by \(U(R)\).
Thus the mean absolute value is at most \(2U(R)\). At a boundary zero,
take a limit from larger radii.

Apply \eqref{eq:poisson} with \(u=R/T\).
By \eqref{eq:growth}, \(CT^{-2}V(R)\le CC_0T^{\eta-2}V(u)\).
Choose \(T\) so the last coefficient is at most \(1/4\).
It follows that \(J(R)\ge c_1 V(R)\).
For \(0<\lambda<1\), convexity gives
\(J(\lambda R)\le V(\lambda R)\le\lambda V(R)\), even below \(r_-\).
Choose \(\lambda<c_1/2\) and use
\[
 J(R)-J(\lambda R)\le\calN(R)\log(1/\lambda),\qquad
 \calN(R)\log 2\le J(2R)\le V(2R).
\]
This proves the zero estimate, with no use of \eqref{eq:curvature}.

\subsection{The likelihood envelope}

For the rest of the proof write \(D=\sqrt{V(R)}\).
Secants on the two outer intervals give
\[
 R\int_{-R}^R F''(t)\,\dd t=R(K'(R)-K'(-R))
 \le K(2R)+K(-2R)\le C D^2 .
\]
Cauchy--Schwarz and \eqref{eq:curvature} now give
\(\Lambda(R)\asymp D\).

For the envelope step we follow \cite[proof of Theorem~1]{GLMM}.
Every likelihood \(P_t(\omega)\) is log-concave in \(t\).
Its maximum equals its left endpoint value plus the integral of its
positive derivative part. Since the derivatives sum to zero at each
\(t\), we obtain the exact formula
\begin{equation}\label{eq:sht}
 S(R)=1+\tfrac12\int_{I_R}\E_t|X-\E_tX|\,\dd t
      \le 1+\tfrac12\Lambda(R).
\end{equation}
For a decoder, summing its success probabilities over the list gives
at most \(S(R)\) because the decision probabilities at any output sum
to one. Hence \((1-\varepsilon)M_\varepsilon(R)\le S(R)\).
Normalize the envelope to the probability
\(Q(\omega)=\sup_{t\in I_R}P_t(\omega)/S(R)\).
With \(\KL(P\|Q)\) denoting relative entropy and
\(\bar P=\int P_t\,\dd\pi(t)\),
\[
 I_\pi(t;\omega)+\KL(\bar P\|Q)
 =\int\KL(P_t\|Q)\,\dd\pi(t)\le\log S(R).
\]

\subsection{A grid that attains the scale}

The Bhattacharyya affinity is determined by a midpoint convexity
gap \cite[Section~2]{NBS}. Direct substitution gives
\begin{equation}\label{eq:aff}
 A(s,t)=\sum_\omega\sqrt{P_s(\omega)P_t(\omega)}
 = e^{F((s+t)/2)-(F(s)+F(t))/2}
 \le e^{-c_0 D^2(s-t)^2/(8R^2)} .
\end{equation}
For the inequality subtract the quadratic \(c_0D^2t^2/(2R^2)\)
from \(F\) and use convexity. Under \(P_s\) the probability
that \(P_t(\omega)\ge P_s(\omega)\) is at most \(A(s,t)\).
Use a grid of spacing \(bR/D\), starting at \(-R\).
The maximal error of maximum likelihood is at most
\(2\sum_{k\ge1}e^{-c_0 b^2k^2/8}\).
Choose \(b\) large enough in terms of \(c_0,\varepsilon\).
There are \(1+\lfloor2D/b\rfloor\) points, which proves
\eqref{eq:common} together with \eqref{eq:sht}.

For later use let \(\pi\) be any prior and
\(B_\pi=\iint A(s,t)\,\dd\pi(s)\dd\pi(t)\).
The following consequence of \cite[Theorem~2(1)]{HO} uses one
observation and order \(1/2\). See also \cite[Eq.~(11)]{KT}
for finite mixtures. We give the short proof. Under the joint law set
\(L=P_t(\omega)/\bar P(\omega)\). Cauchy--Schwarz gives
\[
 \E L^{-1/2}
 =\sum_\omega\sqrt{\bar P(\omega)}\int\sqrt{P_t(\omega)}\,\dd\pi(t)
 \le\sqrt{B_\pi}.
\]
Jensen's inequality yields
\begin{equation}\label{eq:info}
 I_\pi(t;\omega)=\E\log L\ge-\log B_\pi .
\end{equation}
For the uniform \(m\)-point grid of the theorem, summing
\eqref{eq:aff} over the distance in grid steps gives
\[
 B_\pi\le\frac1m\left(1+2\sum_{k\ge1}
   e^{-c_0D^2 k^2/(2(m-1)^2)}\right)\le\frac1m+\frac C D .
\]
Together with \(I_\pi\le\min\{\log m,\log S(R)\}\), this proves the
grid estimate. Taking \(m\ge\max\{2,D\}\) proves \eqref{eq:capacity}
and completes the proof of Theorem~\ref{th:scalar}.

\section{Critical magnetic fields}\label{sec:cw}

For an even log partition function the curvature hypothesis can
follow from a growth condition at two different scales.

\begin{lemma}\label{le:field}
Suppose \(K\) is even, \(K''\) is nonincreasing on \([0,\infty)\),
and on the range of \eqref{eq:growth} we also have
\(V(r)\ge c_1(r/u)^\alpha V(u)\) for some \(\alpha>1\).
There is a fixed \(b>2\), depending only on the growth constants,
such that \eqref{eq:curvature} holds if \(r_-\le R\le r_+/b\).
\end{lemma}

\begin{proof}
Since \(V=2K\), convexity gives
\[
 K'(R)\le K(2R)/R\le C_0 2^\eta K(R)/R,\qquad
 K'(bR)\ge K(bR)/(bR)\ge c_1 b^{\alpha-1}K(R)/R.
\]
Choose \(b\) so the rightmost coefficient exceeds \(C_0 2^\eta\)
by at least one. Then
\((b-1)RK''(R)\ge K'(bR)-K'(R)\ge K(R)/R\).
Evenness and monotonicity finish the proof.
\end{proof}

In a finite zero-field Ising ferromagnet with pair interactions,
take \(X\) to be the total magnetization. Spin reversal gives
evenness, and the Griffiths--Hurst--Sherman inequality \cite{GHS}
makes the magnetization concave in a positive uniform field.
Thus the lemma applies whenever the stated growth estimates hold.

\begin{corollary}\label{co:cw}
On \(m\) spins \(\sigma_i\in\{-1,1\}\), put
\(X=\sum_i\sigma_i\) and give a configuration weight
\(\exp(X^2/(2m)+tX)\). There exist \(A,r_0>0\) such that for
\(A m^{-3/4}\le R\le r_0\),
\[
 \calN(R)\asymp mR^{4/3},\qquad
 M_\varepsilon(R)\asymp_\varepsilon \sqrt m\,R^{2/3},\qquad
 \calC(R)=\tfrac12\log(mR^{4/3})+O(1).
\]
\end{corollary}

These are Lee--Yang zeros in the field variable.
Kabluchko \cite[Corollary~2.7 in the arXiv version]{Kab} identifies
the limiting global distribution of the Curie--Weiss zeros.
Here the radius can shrink to a fixed large multiple of the critical
field scale. The following argument estimates the transform on the real
axis throughout this range.

\begin{proof}
The pair coupling is \(1/m\). Completing the square in a Gaussian
integral and summing the spins gives
\[
 \frac{Z(t)}{Z(0)}=e^{-mt^2/2}\frac{I(t)}{I(0)},\qquad
 I(t)=\int_\R e^{m(ty-U(y))}\,\dd y,\qquad
 U(y)=y^2/2-\log\cosh y.
\]
The function \(U\) is positive away from zero since \(\tanh y<y\)
for \(y>0\). It is comparable to \(y^4\) on \([-1,1]\) by Taylor
expansion and to \(y^2\) outside by continuity and its asymptotics.
Consequently \(I(0)\asymp m^{-1/4}\), also with \(U\) replaced by
\(U/2\). For \(0<t\le1\), Young's inequality in the two regions gives
\(ty\le U(y)/2+Ct^{4/3}\), whence
\(I(t)\le C m^{-1/4}e^{Cmt^{4/3}}\).

Fix a sufficiently small \(a>0\). On
\([at^{1/3},2at^{1/3}]\) we have
\(ty-U(y)\ge at^{4/3}/2\). If \(t\ge m^{-3/4}\), this interval
has length at least \(a m^{-1/4}\).
Taking the upper cutoff small absorbs \(t^2/2\) in the exponent.
Taking the lower cutoff \(C_1 m^{-3/4}\) with \(C_1\) large absorbs
the additive constants after taking logarithms.
We obtain \(V(t)\asymp mt^{4/3}\).
Apply Lemma~\ref{le:field} and Theorem~\ref{th:scalar}, allowing
the fixed margins in both results.
\end{proof}

\section{Random-cluster squares with a common exterior}\label{sec:fk}

\subsection{The experiment and its scales}
Fix \(2<q\le4\). Start with \(d\) disjoint copies of squares
\(B_{n_j}=\{0,\ldots,n_j\}^2\) with all nearest-neighbour bonds.
Identify perimeter vertices in any fixed way, including between
squares, and attach a finite exterior graph through perimeter
vertices only. The interiors remain intact. Keep every original
bond, even a loop created by identification. Write \(N_j\) for the
number of open bonds in square \(j\), and \(k(\omega)\) for the
number of components of the open graph, including isolated vertices.
Our partition function is
\begin{equation}\label{eq:fk}
 Z(t)=\sum_\omega W(\omega_{\rm out})q^{k(\omega)}
                  \prod_{j=1}^d(\sqrt q\,e^{t_j})^{N_j(\omega)}.
\end{equation}
The exterior weight \(W\ge0\) is fixed and not identically zero.
It may, for example, give arbitrary fixed positive fugacities to the
exterior bonds. At real \(t\), normalization gives \(P_t\).
Write \(F=\log Z\) there. The vector \(N=(N_1,\ldots,N_d)\)
is sufficient. The terms of zero base weight may be omitted.

We use the conventions of \cite[Section~1]{Square}, following
Duminil-Copin and Manolescu \cite[Definitions~1.2 and~1.5]{DM}.
For a single field \(h\) the bond parameter is
\(p(h)=\sqrt q\,e^h/(1+\sqrt q\,e^h)\), so \(h\) measures the
change in log odds from criticality.
Write \(\Lambda_s=\{-s,\ldots,s\}^2\) with its induced bonds and
let \(\phi_h\) denote the plane law.
Let \(\Delta(s)\) be the increase at \(h=0\) in the probability
that the bond from \(0\) to \((1,0)\) is open in \(\Lambda_s\)
when its boundary changes from free to wired. Set \(g(s)=s^2\Delta(s)\).
For the horizontal crossing \(\mathcal H_s\) of \(\Lambda_s\),
fix a sufficiently small cutoff \(\delta\) as in \cite{Square},
with \(\phi_0(\mathcal H_s)\in[2\delta,1-2\delta]\) for all \(s\).
Put
\[
 L(h)=\inf\{s\ge1:\phi_h(\mathcal H_s)\notin[\delta,1-\delta]\},
 \qquad \ell(r)=L(-r),\qquad B(n,r)=(n/\ell(r))^2 ,
\]
where \(s\) ranges over integers and the empty infimum is infinity.
The scale in \(g(n)\) is a radius, whereas \(n\) in \(B_n\) is a side.

\begin{theorem}\label{th:patch}
There are \(A,r_0,c>0\) depending only on \(q,\delta\).
Let \(A/g(n_j)\le R_j\le r_0\) for all \(j\), set
\(D_j=n_j/\ell(R_j)\), and let \(\mathcal T=\prod_j[-R_j,R_j]\).
Write \(\calN_j\) for the number of zeros of \(Z(z e_j)\)
in \(|z|\le R_j\), where \(e_j\) is the \(j\)th coordinate vector.
All counts include multiplicities.
\begin{enumerate}
\item For every real \(t\in\mathcal T\),
\[
 \nabla^2 F(t)=\Cov_t(N)\succeq c\,\operatorname{diag}(D_j^2/R_j^2).
\]
The order is the positive semidefinite order.
\item Fix \(R>0\) and \(a\in\R^d\) with \(|a_j|R=R_j\).
The number \(\calN_a(R)\) of zeros of \(Z(az)\) in \(|z|\le R\)
satisfies
\begin{equation}\label{eq:ray}
 \calN_j\asymp D_j^2,\qquad
 \calN_a(R)\asymp\sum_j D_j^2\asymp\sum_j\calN_j .
\end{equation}
In particular the constants in these comparisons are independent of \(d\).
Inactive fields may instead be fixed at arbitrary real values and
omitted from the sums.
\item For lists of vectors in \(\mathcal T\), with one configuration
as observation and the same maximal error criterion as before,
\begin{align}
 \log M_\varepsilon(\mathcal T)
    &=\tfrac12\sum_j\log\calN_j+O_\varepsilon(d),\label{eq:joint1}\\
 \calC(\mathcal T)
    &=\tfrac12\sum_j\log\calN_j+O(d).\label{eq:joint2}
\end{align}
The uniform prior on \(\mathcal T\) attains the capacity up to \(O(d)\).
The logarithm of the Fisher volume
\(\int_{\mathcal T}\sqrt{\det\nabla^2 F(t)}\,\dd t\)
also equals the right side of \eqref{eq:joint2} up to \(O(d)\).
\end{enumerate}
All constants are uniform in the exterior, perimeter identifications
and sizes. The implicit constants may depend on \(q,\delta\).
\end{theorem}

For a single square with any fixed perimeter partition,
\(\calN_1\asymp D_1^2\) is \cite[Theorem~1.1]{Square}.
In this case \eqref{eq:joint1} says
\(M_\varepsilon\asymp_\varepsilon n_1/L(-R_1)\).
To see a genuinely dependent example, identify two distinct perimeter
vertices of the first square with two of the second. If \(C_j\) is
the event of a connection between these vertices inside square \(j\),
the weight relative to the two free squares is proportional to
\(q^{\ind_{C_1}\ind_{C_2}}\). The second identification merges
components unless both connections are present.
All four joint outcomes have positive probability.

\subsection{Estimates on one square}

We specify the inputs from the single-square analysis, including
where the restriction \(q>2\) enters. By
\cite[Propositions~2.1 and~3.3]{Square}, \(\Delta\) is nonincreasing,
\(L\) is nonincreasing on either ray away from zero, and for small \(r>0\)
\[
 L(r)\asymp\ell(r),\qquad r g(\ell(r))\asymp1,\qquad
 \ell(r)\longrightarrow\infty\quad(r\downarrow0).
\]
For some \(0<\gamma<1\) and all \(1\le s\le n\),
\begin{equation}\label{eq:scales}
 c(n/s)^{2-\gamma}\le g(n)/g(s)\le(n/s)^2,\qquad
 \frac{B(n,r)}{B(n,u)}\le C(r/u)^{\beta},
 \quad \beta=\frac{2}{2-\gamma}<2
\end{equation}
for \(0<u\le r\) sufficiently small. The strict inequality
\(\beta<2\) will make the error in \eqref{eq:poisson} negligible.
We use these estimates for fixed \(q\), including \(q=4\).

\begin{lemma}\label{le:local}
Consider one square of side \(n\) with any fixed partition of its
perimeter. Let \(N_*\) be its open count and \(m_n=2n(n+1)\).
For \(R g(n)\ge A_0\) and \(R\) sufficiently small, put
\(D=n/\ell(R)\). Then \(D\ge1\) and uniformly for \(|h|\le R\),
\begin{equation}\label{eq:local}
 \Var_h N_*\ge cD^2/R^2,\qquad
 \left|\E_h N_*-m_n/2\right|\le CD^2/R.
\end{equation}
\end{lemma}

\begin{proof}
Take \(A_0\) large enough that \(n\ge\ell(R)\), using
\eqref{eq:scales} and \(Rg(\ell(R))\asymp1\).
For the mean, monotonicity reduces the estimate to \(h=\pm R\).
The plane and boundary estimates in \cite[Lemmas~3.1 and~3.2]{Square}
give an error from \(m_n/2\) at most
\[
 C\{g(n)+n^2\Delta(L(h))\}\le C'n^2\Delta(\ell(R))\asymp D^2/R .
\]
Here \(\Delta\) at lengths within a fixed factor is comparable by
\eqref{eq:scales}.

For the variance, \(L(h)\ge c_2\ell(R)\) on the whole interval.
Use the relative mixing estimate of \cite[Proposition~2.1(ii)]{Square}.
Choose an integer \(b\) large enough that, in a box of radius \(bs\)
with any perimeter partition, the probability of any event in the
concentric box of radius \(s\) is at least half its plane probability.
Indeed the relative error is at most \(b^{-\kappa}\) for some
\(\kappa>0\) once \(b\) exceeds the fixed separation constant.
Choose \(s\) divisible by four and comparable to a sufficiently small
fixed multiple of \(\ell(R)\) so that \(s\le L(h)\) and
\(2bs+1\le\ell(R)\). The upper cutoff on \(R\) makes rounding harmless.

Let \(Y\) count the open bonds in \(\Lambda_{s/2}\).
The plane crossing estimate of \cite[Proposition~2.1(v)]{Square}
gives \(\Cov_h(Y,\ind_{\mathcal H_s})\ge c s^2\Delta(s)\)
by summation over bonds. Hence \(\Var_h Y\ge c g(s)^2\) in the
plane. Pack at least \(c(n/\ell(R))^2\) disjoint translates of
\(\Lambda_{bs}\) in the square using a grid of stride \(2bs+1\).
Condition off each box and apply the relative comparison, then average.
The lower bound on the marginal density transfers the variance bound
with a factor \(1/2\), by minimizing the second moment about a constant.

Finally, the finite random-cluster measure is positively associated by
the FKG inequality \cite{FKG}. Indeed the component count is
supermodular by submodularity of graph rank, so the weight is
log-supermodular, also on a quotient graph with loops.
All cross terms between the inner counts and the remaining bonds
are nonnegative. Adding the variances and using
\(g(s)\asymp g(\ell(R))\asymp1/R\) gives the claim.
\end{proof}

\subsection{Conditioning on one sign}\label{sec:sign}

Conditional on the exterior and the complete configurations in any
subcollection of squares, the remaining squares have a random-cluster
law with an induced perimeter partition. Contract the exposed open
edges and delete the exposed closed edges. Components left entirely
outside the remaining graph contribute a constant factor.
Consequently the remaining counts are conditionally associated,
even though the original mixture over exteriors need not be.
Conditioning off square \(j\) and averaging the mean bound in
Lemma~\ref{le:local} yields
\begin{equation}\label{eq:slopes}
 \left|\partial_j F(t)-m_{n_j}/2\right|\le C D_j^2/R_j
 \qquad(t\in\mathcal T).
\end{equation}

Here is the argument for arbitrary signs.
Suppose the variance of each \(N_j\), conditional on the exterior
and all other squares, is at least \(v_j\).
For \(u\in\R^d\), reveal the exterior and all squares with \(u_j\le0\).
Write \(\mathcal G\) for the revealed information. Total variance
and conditional association give
\begin{align*}
 \Var\bigg(\sum_j u_j N_j\bigg)
 &\ge \E\Var\bigg(\sum_{u_j>0}u_jN_j\,\bigg|\,\mathcal G\bigg)\\
 &\ge \sum_{u_j>0} u_j^2\,\E\Var(N_j\mid\mathcal G)
 \ge \sum_{u_j>0}u_j^2 v_j .
\end{align*}
The last inequality uses total variance again, now revealing all
remaining squares except \(j\). Apply the same argument to \(-u\).
The larger of the two bounds is at least
\(\frac12\sum_j u_j^2 v_j\). With \(v_j=cD_j^2/R_j^2\) from
Lemma~\ref{le:local}, this proves part 1 of Theorem~\ref{th:patch}.

\subsection{Adding zero counts along a signed direction}

Absorb any inactive squares in the exterior. Put
\(B=\sum_j B(n_j,R_j)=\sum_j D_j^2\), and use the centered
transform
\[
 G_a(z)=\frac{Z(az)}{Z(0)}\exp(-z\,a\cdot\nabla F(0)).
\]
Use \(K_a,J_a,U_a\) as in Section~\ref{sec:proof}. The slope
bound \eqref{eq:slopes} with doubled radii gives
\(|K_a'(h)|\le CB/R\) on \([-2R,2R]\), by \eqref{eq:scales}
and \(|a_j|=R_j/R\). Choose \(r_0\) small enough for these doubled
radii throughout. Integrating and using positivity gives
\begin{equation}\label{eq:outer}
 U_a(\lambda R)\le C\lambda B\qquad(0<\lambda\le2).
\end{equation}

Fix \(T\ge2\) for the moment and require \(A\ge T A_0\).
Part 1, applied at the smaller radii \(R_j/T\), yields
\[
 K_a''(h)\ge c(T/R)^2\sum_j B(n_j,R_j/T)
          \ge c'(T/R)^2 T^{-\beta} B
        \qquad (|h|\le R/T).
\]
The constants are independent of \(T,d\).
Integrating twice, \(K_a(\pm R/T)\ge c''T^{-\beta}B\).
Thus \eqref{eq:poisson} and \eqref{eq:outer} give
\(J_a(R)\ge(c''T^{-\beta}-CT^{-2})B\).
Choose \(T\) large enough to make this coefficient positive,
then fix \(A\). As in Section~\ref{sec:proof}, subtract
\(J_a(\lambda R)\) for a sufficiently small fixed \(\lambda\),
and use \(J_a(2R)\) for the upper bound.
This gives \(\calN_a(R)\asymp B\).
Applying this argument to one active coordinate at a time gives
the other comparisons in \eqref{eq:ray}. No common period of the
fields is needed.

A lower cutoff for each active square cannot in general be replaced
by a condition on the sum alone. Fix a square and choose a small
positive radius where its free partition function has no zeros
in the closed disk. Join \(d\) copies at just one vertex and give
them all the same field. The partition function is a constant
times the \(d\)th power of the original one. It remains zero-free
there while \(d\,B(n,R)\) tends to infinity.

\section{Several separately adjustable fields}\label{sec:joint}

To finish the proof we isolate a real-variable comparison. It explains
why bounds on individual mean ranges suffice in place of a pointwise
upper bound on the covariance matrix.

\begin{proposition}\label{pr:vector}
Let a finite exponential family have natural parameter \(x\) in
\(U=\prod_{j=1}^d[-D_j,D_j]\), \(D_j\ge1\).
Suppose its log partition function \(f\), after subtracting a linear
function if necessary, satisfies
\begin{equation}\label{eq:vector}
 \nabla^2 f\succeq c I_d,\qquad |\partial_j f|\le C D_j\qquad(x\in U).
\end{equation}
Then
\[
 \log M_\varepsilon(U)=\sum_j\log D_j+O_\varepsilon(d),\qquad
 \calC(U)=\sum_j\log D_j+O(d).
\]
The information lower bound holds for the uniform prior.
The log Fisher volume is \(\sum_j\log D_j+O(d)\).
The constants depend only on \(c,C\) and, for decoding, \(\varepsilon\).
\end{proposition}

To apply the proposition, take \(x_j=t_j D_j/R_j\) and
\(f(x)=F(t)-\sum_j t_j m_{n_j}/2\).
Part 1 of Theorem~\ref{th:patch} and \eqref{eq:slopes} give
\eqref{eq:vector}. The Jacobian of this diagonal change cancels
the two Hessian factors in the Fisher volume element.
Since \(\log\calN_j=2\log D_j+O(1)\) by part 2, the proposition
proves part 3.

\begin{proof}[Proof of Proposition~\ref{pr:vector}]
Put \(H=\prod_jD_j\), so \(|U|=2^d H\).
The lower volume bound follows from the determinant lower bound.
The map \(\nabla f\) is injective by strong convexity. Its image lies
in a box of volume at most \(C^d|U|\).
By change of variables and Cauchy--Schwarz,
\[
 \int_U\sqrt{\det\nabla^2 f}\,\dd x
 \le |U|^{1/2}\left(\int_U\det\nabla^2 f\,\dd x\right)^{1/2}
 = |U|^{1/2}|\nabla f(U)|^{1/2}.
\]

\paragraph{Lower bounds.}
By the vector version of \eqref{eq:aff},
\(A(x,y)\le\exp(-c\|x-y\|^2/8)\).
Integrating in \(y\) over all of \(\R^d\) for the upper estimate
gives \(B_\pi\le C_1^d/H\) for uniform \(\pi\) on \(U\).
Equation~\eqref{eq:info} applies unchanged, proving the information
lower bound.

Use the random coding and expurgation argument of
Gallager \cite[Section~II]{Gallager} with one observation.
Sample \(m=1+\lfloor\varepsilon/(2B_\pi)\rfloor\) independent
points from \(\pi\). For each point, the probability that a specified
other point matches or beats its likelihood is at most their affinity.
The expected average error of maximum likelihood is therefore at most
\((m-1)B_\pi\le\varepsilon/2\).
Some list of distinct points has this average error or smaller.
Keep the half with smallest error, rounding up. Each retained point
has error at most \(\varepsilon\), and deleting competitors cannot
increase the error with consistent tie breaking. This yields the
claimed lower bound on \(\log M_\varepsilon\).

\paragraph{Upper bounds.}
We construct a relative entropy cover, as used for information bounds
in \cite[proof of Theorem~1]{YB}. Define
\(\Psi(x)=x+\nabla f(x)\). The exponential-family likelihood ratio gives
\begin{align*}
 \KL(P_x\|P_y)+\KL(P_y\|P_x)
 &= (x-y)\cdot(\nabla f(x)-\nabla f(y))\\
 &\le \tfrac14\|\Psi(x)-\Psi(y)\|^2.
\end{align*}
The inequality follows by expanding the square of the difference
between \(x-y\) and \(\nabla f(x)-\nabla f(y)\).
The image lies in the box with half-widths \((1+C)D_j\).
Partition the image by unit cubes, assigning faces just once.
At most \(C_2^d H\) cells are needed. In each nonempty cell
take the law \(Q\) of a representative. Every member of that cell has
\(\KL(P_x\|Q)\le d/4\).

For any prior the cell label costs at most \(\log H+d\log C_2\)
nats. Within a cell the information is at most \(d/4\), by the
relative entropy identity used after \eqref{eq:sht}. This proves
the capacity bound. For a decodable list let \(E_x\) be success for
word \(x\), including an independent random seed if needed.
Grouping success and failure in relative entropy gives
\[
 d/4\ge\KL(P_x\|Q)\ge (1-\varepsilon)\log(1/Q(E_x))-\log 2.
\]
Here both laws include the same seed when present.
The success events are disjoint, so a single cell contains at most
\(\exp((d/4+\log2)/(1-\varepsilon))\) words.
Multiplying by the cell count proves the remaining upper bound.
\end{proof}

\paragraph{Scope.}
The counts refer to disks in one complex variable, including for
several fields. The comparison controls the number of zeros with
multiplicity. Determining their individual arguments would require
additional information.

\section*{AI assistance}
AI tools were used to develop the arguments, search the literature,
carry out separate informal proof checks and draft the manuscript.
These checks do not constitute peer review.

\end{document}